\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{prop}{Proposition}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\vp}{v_p}
\newcommand{\R}{\mathbb R}
\newcommand{\calD}{\mathcal D}
\newcommand{\calL}{\mathcal L}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calM}{\mathcal M}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={The banana integral and an inhomogeneous Calabi–Yau equation},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[The banana integral and its source]{The banana integral and an inhomogeneous Calabi--Yau equation}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
The equal-mass three-loop Feynman integral leads to two positive measures with supports $[0,16]$ and $[0,4]$. We use the difference between their supports to construct intervals with rational endpoints containing $\zeta(3)$. We prove that a Chebyshev polynomial minimizes the interval width within a specified class. The result applies to the original integral, its Hadamard product with the generating function of the central binomial coefficients and all iterates of this operation. For the first product we identify the source term and boundary conditions for the operator AESZ 16. At degrees $p^s$ we obtain a uniform congruence for the transformed numerators.
\end{abstract}
\maketitle
\section{The approximation theorem}
Let $D_0=1,D_1=4$ and $W_0=0,W_1=1$. For $n\ge1$ both sequences satisfy
\begin{equation}
 (n+1)^3Y_{n+1}=2(2n+1)(5n^2+5n+2)Y_n-64n^3Y_{n-1}.
 \label{rec}
\end{equation}
Write $C_n=\binom{2n}n$, $h_n=C_n/4^n$. For an integer $r\ge0$ define two linear functionals on polynomials by
\[
 \calA_r(X^n)=h_n^rD_n,\qquad \calB_r(X^n)=h_n^r W_n .
\]
We call a real polynomial $P$ admissible if $|P|\le1$ on $[0,4]$ and $A=\calA_r(P)>1$. For such a polynomial set $B=\calB_r(P)$ and
\[
 I_r(P)=\left(\frac{24B}{7(A+1)},\ \frac{24B}{7(A-1)}\right).
\]
\begin{thm}\label{real}
We always have $\zeta(3)\in I_r(P)$. Among admissible real polynomials of degree at most $N$, the unique minimizer of the interval width is
\[
 P_N(X)=T_N((X-2)/2),\qquad T_N(\cos u)=\cos(Nu),
\]
for $r=0,1$ and every $N\ge2$, and for each fixed $r$ once the degree reaches an effective threshold. With $\nu=(3+r)/2$ and $\rho=7+4\sqrt3$ we have
\[
 |I_r(P_N)|\sim 2\zeta(3)(2\pi/\sqrt3)^\nu N^\nu\rho^{-N}.
\]
\end{thm}
The endpoints for $P_N$ are rational. The comparison is by degree and concerns the interval obtained from the two shifts $P\pm1$. It gives no estimate for the size of the denominator in lowest terms or for the irrationality exponent.

\section{The amplitude, the period, and the two coordinates}
We work in two dimensions with all four masses equal to one and use the normalization of Bloch, Kerr, and Vanhove \cite[\S{}2]{bkv}. Let
\[
 R(x)=\left(1+\sum_{j=1}^3x_j\right)
       \left(1+\sum_{j=1}^3x_j^{-1}\right),\qquad
 I(T)=\int_{\R_{>0}^3}\frac{1}{R(x)-T}\prod_{j=1}^3\frac{dx_j}{x_j}.
\]
In the positive orthant, $R\ge16$ by the Cauchy--Schwarz inequality. The integral is holomorphic on $\mathbb C\setminus[16,\infty)$ since on compact subsets the integrand is bounded by a constant times $1/R$. To see convergence, put $x_j=e^{y_j}$ and use $R(e^y)\ge \exp(\max_j |y_j|)$.

Theorems 2.1.1, 2.2.1, and 7.2.1 of \cite{bkv} give
\begin{align}
 I(T)&=8\int_0^\infty x I_0(\sqrt{T}\,x)K_0(x)^4\,dx
                \quad (0\le T<16),\qquad I(0)=7\zeta(3),\label{bessel}\\
 \mathcal P_T I&=-24,\nonumber\\[-4pt]
 \mathcal P_T&=T^2(T-4)(T-16)\partial_T^3+
 6T(T^2-15T+32)\partial_T^2\nonumber\\
 &\hspace{12mm}+(7T^2-68T+64)\partial_T+T-4 .\label{PT}
\end{align}
Here $I_0,K_0$ are the modified Bessel functions. Let $\theta=z\,d/dz$ and set
\[
 \calD=\theta^3-2z(2\theta+1)(5\theta^2+5\theta+2)
                  +64z^2(\theta+1)^3.
\]
For $G=\sum D_nz^n$ and $W=\sum W_nz^n$ we have $\calD G=0$ and $\calD W=z$ by \eqref{rec}. The substitution $T=64z$ gives $T\mathcal P_T=64\calD$. By uniqueness of the holomorphic solution with prescribed constant term,
\begin{equation}
 I(64z)=7\zeta(3)G(z)-24W(z).\label{origin}
\end{equation}
This identity holds initially on $|z|<1/16$, up to the first nonzero singular point of the operator. The left-hand side gives the analytic continuation of the combination. In particular, $I'(0)=(7\zeta(3)-6)/16$.

\markbox{At $T=\infty$ the coordinate is $Z=1/T$, and direct substitution gives $\mathcal P_T(-Zf(Z))=\calD_Z f(Z)$. The holomorphic period of the K3 surface is $-ZG(Z)$ in the convention of \cite[Eq.~2.3.13]{bkv}. The full amplitude satisfies \eqref{PT}. The change of variable $T\mapsto 64/T$ interchanges the two coordinates and exchanges the pseudothreshold $4$ with the threshold $16$. The physical cut is studied in \cite{PG26}.}

Indeed, integrating $(R-T)^{-1}$ over the unit torus with respect to normalized logarithmic measure gives $-Z\sum_{n\ge0}\operatorname{CT}(R^n)Z^n$ for $|T|>16$. The homogeneous equation and the initial term yield $D_n=\sum_{i+j+k+l=n}\binom{n}{i,j,k,l}^{\!2}$, the Domb numbers.

\section{The Hadamard product with central binomial coefficients and the boundary condition for AESZ 16}
Let $\mathcal B F=\sum C_n f_nz^n$ for $F=\sum f_nz^n$. In this section $\mathcal B$ without a subscript denotes the Hadamard product. The fourth-order operator
\begin{align}
 \calL_4={}&\theta^4-4z(2\theta+1)^2(5\theta^2+5\theta+2)\nonumber\\
 &+256z^2(2\theta+1)(\theta+1)^2(2\theta+3)
 \label{AESZ}
\end{align}
satisfies $[z^n]\calL_4\mathcal B F=n C_n[z^n]\calD F$. This follows from $n C_n=2(2n-1)C_{n-1}$. It is the construction $I*\alpha$, AESZ 16, in the catalogue \cite[entry 2.52]{avs}, with the normalization of \cite{PG11}. In our convention the first linear factor of the quadratic term is $2\theta+1$, as one can also check from the coefficients $1,8,168$.

Define $J=\mathcal B[I(64\,\cdot)]$. Then
\begin{align}
 \calL_4J&=-48z,\qquad J(0)=7\zeta(3),\qquad J'(0)=56\zeta(3)-48,
 \label{J}\\
 J(z)&=\frac1\pi\int_0^1\frac{I(256zu)}{\sqrt{u(1-u)}}\,du
   =8\int_0^\infty x I_0(8\sqrt z\,x)^2 K_0(x)^4\,dx.
 \label{Jb}
\end{align}
The first integral follows from the beta moment $h_n$. For the second, when $0\le z<1/16$, we apply Tonelli's theorem to \eqref{bessel} and use the identity
\[
 \frac1\pi\int_0^1 I_0(2y\sqrt u)\frac{du}{\sqrt{u(1-u)}}
 =I_0(y)^2,
\]
since the coefficient of degree $2n$ on both sides is $C_n/(4^n(n!)^2)$. In particular, $J$ extends to the plane cut along the positive real axis from $1/16$ onwards. This continuation is holomorphic at $1/64$, the first positive singular point of \eqref{AESZ}.

\begin{prop}\label{modval}
For $f(\tau)=(\eta(\tau)\eta(2\tau)\eta(3\tau)\eta(6\tau))^2$,
\[
 J(1/64)=12L(f,3).
\]
Among the solutions of $\calL_4Y=-48z$ holomorphic at zero, $J$ is the only one whose continuation along the real axis is also holomorphic at $1/64$.
\end{prop}
\begin{proof}
The value follows from \eqref{Jb} by Zhou's Theorem 4.2.3 \cite{zhou}, which evaluates the moment $\mathrm{IKM}(2,4;1)$ as $3L(f,3)/2$. The difference of two solutions holomorphic at zero is a multiple of $\mathcal B G$. In \S{}4 we prove that the derivative of the latter diverges at $1/64$.
\end{proof}
This distinguishes the particular solution from a homogeneous period of the operator of Calabi--Yau type. The calculation requires no prior identification of the source term with an algebraic cycle on a projective compactification. The arithmetic comparison of this period with modular symbols is developed in \cite{PG16}.

\section{Two positive measures and the endpoints of their supports}
Set $Z_0=7\zeta(3)$ and $\calM_r=Z_0\calA_r-24\calB_r$. We use angular variables $\theta_j,\phi_k$ with normalized uniform measure on each circle. Define
\[
 V=\prod_{k=1}^r\cos^2(\phi_k/2),\quad
 X_+=|1+e^{i\theta_1}+e^{i\theta_2}+e^{i\theta_3}|^2 V,\quad
 X_-=\frac{64V}{R(e^y)}.
\]
The empty product equals one. For $\calA_r$ we take the distribution of $X_+$, and for $\calM_r$ we take the pushforward under $X_-$ of the product of the measure $d^3y\,R(e^y)^{-1}$ with the $r$ angular measures. Indeed, the moments of $V$ are $h_n^r$, and \eqref{origin} gives
\[
 Z_0D_n-24W_n=64^n\int_{\R^3}\frac{d^3y}{R(e^y)^{n+1}}.
\]
Continuity and the extreme values show that the supports are $[0,16]$ and $[0,4]$. The masses are $1$ and $Z_0$. The moment series represent integrals of $(1-tX)^{-1}$ and are holomorphic outside $[1/16,\infty)$ and $[1/4,\infty)$, respectively. To recover the products with $C_n^r$, set $t=4^r z$.

\begin{lem}\label{lap}
For fixed $r$ and $\nu=(3+r)/2$ we have
\begin{align*}
 \calA_r(X^n)&\sim 2\pi^{-\nu}16^n n^{-\nu},&
 \calM_r(X^n)&\sim \pi^{(3-r)/2}4^n n^{-\nu},\\
 \calA_r(P_N)&\sim (\sqrt3/(2\pi))^\nu \rho^N N^{-\nu}.
\end{align*}
\end{lem}
\begin{proof}
At the maximum of each variable we use $H=4\,\mathrm{Id}_3-\mathbf1\mathbf1^t$, whose determinant is $16$. The ratio of $X_\pm$ to its maximum has the expansion $1-v^t H v/16-\sum\phi_k^2/4+O(\|(v,\phi)\|^4)$, with $v=\theta$ or $y$. This maximum is unique. Outside a fixed neighborhood the contribution is exponentially small relative to the maximum raised to the same power, since the measure is finite and $X_-\to0$ as $\|y\|\to\infty$. Rescaling by $\sqrt n$ and applying dominated convergence with a Gaussian majorant gives the two asymptotic formulas, using the densities $(2\pi)^{-3-r}$ and $16^{-1}(2\pi)^{-r}$ at zero. For $X>4$ set $b(X)=\operatorname{arcosh}((X-2)/2)$. Then $P_N(X)=\cosh(Nb(X))$, $e^{b(16)}=\rho$, and $16b'(16)=2/\sqrt3$. Repeat the first calculation with $n$ replaced by $2N/\sqrt3$ and prefactor $\rho^N/2$. The contribution from $X\le4$ is bounded.
\end{proof}
In particular, $[z^n]\mathcal B G\sim 2\cdot64^n/(\pi^2n^2)$ and $[z^n]J\sim\pi\,16^n/n^2$. At their respective radii of convergence the functions have finite values and their derivatives diverge logarithmically. This completes the proof of Proposition~\ref{modval}.

\textbf{Operators for the first few iterations.}
The series with coefficients $C_n^r(Z_0D_n-24W_n)$ satisfies, for $0\le r\le3$, the equation with source term $-24\cdot2^r z$ and operator
\[
 \theta^{3+r}-2^rz(2\theta+1)^{r+1}(10\theta^2+10\theta+4)
 +64\cdot4^r z^2(2\theta+1)^r(2\theta+3)^r(\theta+1)^{3-r}.
\]
Indeed, multiply the recurrence at index $n$ by $n^r C_n^r$. For $r>3$ the term involving the index two steps lower has denominator $(n-1)^{r-3}$. Multiplying each equation for $n\ge2$ by this factor gives the homogeneous operator
\begin{align*}
 &\theta^{3+r}(\theta-1)^{r-3}
 -2^rz\theta^{r-3}(2\theta+1)^{r+1}(10\theta^2+10\theta+4)\\
 &\qquad +64\cdot4^rz^2(2\theta+1)^r(2\theta+3)^r.
\end{align*}
The terms of degrees zero and one vanish identically. We recover the source term by prescribing the data $Z_0$ and $2^r(4Z_0-24)$ in these degrees. This procedure does not establish that the operator has minimal order. For the transport of source terms in other dimensions, see \cite{PG17}.

\section{An optimality criterion by interpolation}
Write $A(P)=\calA_r(P)$, $B(P)=\calB_r(P)$, and $M(P)=\calM_r(P)$. If $P$ is admissible, it is nonconstant and $|M(P)|<Z_0$ because the measure has full support. The identity $24B(P)=Z_0 A(P)-M(P)$ gives $B(P)>0$ and $\zeta(3)\in I_r(P)$. The width $w(P)$ satisfies
\begin{equation}
 w(P)=\frac{48 B(P)}{7(A(P)^2-1)},\qquad
 \frac{2\zeta(3)}{A(P)+1}< w(P)<\frac{2\zeta(3)}{A(P)-1}.
 \label{width}
\end{equation}
Lemma~\ref{lap} proves the asymptotic formula in Theorem~\ref{real}. It also gives the estimate for the original Domb approximation,
\[
 \frac{7\zeta(3)}{24}-\frac{W_n}{D_n}
   \sim \frac{\pi^3}{48}\,4^{-n}.
\]
The limit is classical in the literature on Bessel moments \cite{do,shv}. To establish optimality of the new interval we must control both functionals simultaneously.

Let $y_j=\cos(j\pi/N)$, $0\le j\le N$, and let $\ell_j(Y)$ be the fundamental interpolation polynomial at these nodes. Write $L_j(X)=\ell_j((X-2)/2)$, $d_j=(-1)^j A(L_j)$, $b_j=(-1)^j B(L_j)$. In what follows $A=A(P_N)$ and $B=B(P_N)$.

\begin{lem}\label{criterion}
If $A>1$, if all the $d_j$ are positive, and if
\[
 \max_j\frac{b_j}{d_j}
 \ \le\ \max\left\{\frac{B}{A-1},\frac{2B}{A+1}\right\},
\]
then $P_N$ is the unique minimizer of $w$ in Theorem~\ref{real}.
\end{lem}
\begin{proof}
For a competing polynomial $P\ne P_N$ set $e_j=1-(-1)^j P(2+2y_j)\ge0$. At least one of these quantities is positive. By interpolation,
\[
 A-A(P)=\sum e_jd_j=\delta>0,\qquad B-B(P)=\sum e_j b_j .
\]
If $A(P)\le A-2$, then \eqref{width} gives $w(P)>w(P_N)$. Otherwise $A+A(P)>\max\{A+1,2A-2\}$ and the hypothesis implies
\[
 \frac{B-B(P)}{\delta}
 \le\max_j b_j/d_j <\frac{B(A+A(P))}{A^2-1}.
\]
Multiplying by $\delta$ and rearranging gives $B(P)/(A(P)^2-1)> B/(A^2-1)$.
\end{proof}
The criterion is effective and involves only algebraic numbers. The passage to the exact minimum uses the difference between the upper endpoints of the two supports.

\textbf{Scope of the criterion.} The proof uses only the facts that $A$ comes from a probability measure, that $M$ comes from a positive measure of mass $Z_0$ with support $[0,4]$, and that $24 B=Z_0 A-M$. If the first measure has compact support in $[0,\infty)$ and positive mass on some interval $[4+\epsilon,L]$, the argument in \S{}6 gives optimality for all sufficiently large degrees. Indeed, the signed cardinal functions grow at least as fast as $c\,e^{N b(4+\epsilon)}/N$ on that interval. They are positive on the rest of $X>4$ and bounded by two on $[0,4]$. No explicit density is needed.

\section{An effective degree threshold and the initial cases}
With $c_0=c_N=2$ and $c_j=1$ for the remaining indices, discrete cosine orthogonality gives
\begin{equation}
 \ell_j(Y)=\frac{1+(-1)^jT_N(Y)+
     2\sum_{k=1}^{N-1}\cos(kj\pi/N)T_k(Y)}{Nc_j}.
 \label{dct}
\end{equation}
It suffices to evaluate at the nodes and sum geometric progressions. On $[-1,1]$ we have $|\ell_j|\le2$. For $Y>1$,
\[
 (-1)^j\ell_j(Y)=
 \frac{(Y^2-1)T_N'(Y)}{c_jN^2(Y-y_j)}>0,
\]
by the zeros of $(Y^2-1)T_N'$. For $5\le Y\le7$ this expression is at least $9^N/(12N)$, since $\sqrt{Y^2-1}\ge4$ and $\sinh(N\operatorname{arcosh}5)\ge9^N/3$.

If all the angles in $X_+$ have absolute value at most $u=1/(2\sqrt{r+1})$, then $X_+/16\ge(1-u^2)(1-r u^2/4)\ge3/4$. The mass of the cube is $(u/\pi)^{3+r}\ge[8(r+1)]^{-3-r}$. Hence
\begin{equation}
 d_j\ge \frac{9^N}{12N[8(r+1)]^{3+r}}-2.
 \label{bound}
\end{equation}
It suffices that $9^N\ge120N[8(r+1)]^{3+r}$. Indeed, $d_j\ge8$. Since $P_N=\sum_j(-1)^j L_j$, we have $A=\sum_j d_j$. More generally, if $d_j\ge4$ and $A\ge7$, then
\[
 24 b_j/d_j\le Z_0+2Z_0/d_j\le3Z_0/2
 <48B/(A+1),
\]
by $|M(L_j)|\le2Z_0$ and $24B>Z_0(A-1)$. Thus Lemma~\ref{criterion} applies.

The sufficient bound holds from $N=6$ onwards for $r=0$ and from $9$ onwards for $r=1$. In the ranges $4\le N<6$ and $4\le N<9$, respectively, \eqref{dct} gives
\[
 d_j\ge \frac{A-1-2\sum_{k=1}^{N-1}|A(P_k)|}{2N},
\]
with minima $111/2$ and $6581/512$ in the two lists. For lower degrees, \eqref{dct} gives directly
\begin{center}
\begin{tabular}{rrrrrr}\toprule
$r$ & $N$ & $A$ & $B$ & $\min d_j$ & $\max b_j/d_j$\\\midrule
0&2&7&$5/2$&$3/2$&$5/12$\\
0&3&61&$1153/54$&8&$937/2592$\\
1&2&$9/4$&$11/16$&$5/8$&$11/20$\\
1&3&$33/2$&$1259/216$&$11/6$&$535/1188$\\\bottomrule
\end{tabular}
\end{center}
Every row satisfies the criterion. This proves Theorem~\ref{real}. In degree one, $A(P_1)=1,0$ for $r=0,1$, respectively. For any affine polynomial bounded in absolute value by one on $[0,4]$, $A(P)$ is its value at the mean $4/2^r\in[0,4]$. Thus the admissible class is empty in degree one.

\section{The rational change of variable and the arithmetic of the numerators}
The transformation also has a series representation. If $Y$ is any of the preceding functionals and $F(t)=\sum Y(X^n)t^n$,
\begin{equation}
 \sum_{N\ge0}Y(P_N)w^N
 =\frac12F(0)+\frac{1-w}{2(1+w)}
      F\!\left(\frac{w}{(1+w)^2}\right).
 \label{trans}
\end{equation}
This follows by summing the Chebyshev recurrence. The smaller preimage of $t=1/16$ is $w=\rho^{-1}$, and $t=1/4$ corresponds to $w=1$. In the case $r=1$ the parameter of $J$ is $z=t/4$.

For $N\ge1$ set $R_N=2P_N$ and $c_{N,k}=[X^k]R_N$. Before reducing the fractions at the endpoints of the interval, we scale the rational numerator to clear powers of two, obtaining
\[
 B_{r,N}^*=2\cdot4^{rN}\calB_r(P_N)
     =\sum_{k=1}^N c_{N,k}\,4^{r(N-k)}C_k^rW_k.
\]
In particular, this expression does not imply that the numerator and denominator of the approximation are coprime.

\begin{thm}\label{padic}
Let $p\ge5$ be prime, $s\ge1$, $N=p^s$, and $r\ge0$. In $\Zp$ we have
\[
 \boxed{\displaystyle
 N^3 B_{r,N}^*\equiv C_p^r\,p^3W_p
 \pmod {p^{\,4+\min(1,r)}} .}
\]
The exponents four and five are optimal as uniform bounds for $r=0$ and $r=1$, respectively.
\end{thm}

We shall use two properties of $W$,
\begin{equation}
 \vp(W_k)\ge-3\lfloor\log_p k\rfloor,\qquad
 p^{3s}W_{p^s}\equiv p^3W_p\pmod{p^5}\quad(k\ge1,\ s\ge1).
 \label{base}
\end{equation}
In \S\S{}8--9 we prove these directly to the stated precision. The supplement \cite{sup} to \cite{PG12} studies a stronger descent for the untransformed terms.

\begin{proof}[Proof of Theorem~\ref{padic} from \eqref{base}]
For $1\le k\le N$ we have
\[
 c_{N,k}=(-1)^{N-k}\frac{2N}{N+k}\binom{N+k}{2k}
\]
by the recurrence $R_{N+1}=(X-2)R_N-R_{N-1}$. For $k<N$ the quotient contributes $s-\vp(k)\ge1$ factors of $p$. By \eqref{base}, $N^3W_k$ contributes at least three. If $\vp(k)=s-1$, write $k=j p^{s-1}$. When $2j<p$, Lucas's theorem gives divisibility of the binomial coefficient in the formula by $p$, and when $2j>p$, the carry makes $C_k$ divisible by the same prime. This gives at least five factors for $r\ge1$. The index $k=N$ has coefficient one. The quotient $C_N/C_p$ is one modulo $p^5$ by the initial calculation in \S{}8. We may make this substitution in the last term because $N^3 W_N$ is integral in $\Zp$ by \eqref{base}.
\end{proof}

\section{Five digits by modular coefficient extraction}
For $s\ge2$, dividing $C_N$ by $C_{N/p}$ leaves $\prod_{1\le j<N,\,p\nmid j}(1+N/j)$. Pairing $j$ with $N-j$ gives $1+2N^2/(j(N-j))$. The sum over the pairs of the reciprocals of these denominators is zero modulo $p$ by reduction to the units. Thus $C_N\equiv C_{N/p}\bmod p^5$. For $p=5$, $s=1$, the residues of $N^3B_{r,N}^*-C_p^rp^3W_p$ modulo $5^6$ are $14375$ and $6250$ for $r=0,1$, with valuations four and five.

\textbf{Proof of \eqref{base}.}
We use the signed parametrization of \cite[\S{}9.7]{beu} and write $q=e^{2\pi i\tau}$, $\eta_j=\eta(j\tau)$,
\[
 t=\left(\frac{\eta_2\eta_6}{\eta_1\eta_3}\right)^6,\qquad
 \Theta=G(-t)=\frac{(\eta_1\eta_3)^4}{(\eta_2\eta_6)^2},\qquad
 M=\Theta\,q\,t'/t,\quad g=tM .
\]
Here $t=q+O(q^2)$ and $q/t$ has integral coefficients. With $E(q)=1/240+\sum_{j\ge1}\sigma_3(j)q^j$ we have
\[
 M=2E(q)-32E(q^2)-18E(q^3)+288E(q^6),\qquad
 g=E(q)-E(q^2)-9E(q^3)+9E(q^6).
\]
Indeed, $M,g$ have weight four on $\Gamma_0(6)$. The logarithmic derivative of the modular unit $t$ is holomorphic at the cusps, and so are $\Theta,t\Theta$ by their eta products. The Sturm bound is four, and the expansions $M=1+2q-14q^2+38q^3-142q^4+\cdots$ and $g=q+8q^2+19q^3+64q^4+\cdots$ verify both identities.

Let $\delta=q\,d/dq$. The symmetric square of the equation $(1+20t+64t^2)\theta_t^2+(10t+64t^2)\theta_t+2t+16t^2$ gives $\calD_{-t}(\Theta h)=\delta^3h/M$. To see this, note that $\delta\log t=\Theta\sqrt{1+20t+64t^2}$ by the same Sturm bound after squaring, with $\delta\log t=1+6q+6q^2+42q^3+6q^4+\cdots$. The Wronskian therefore gives $y_1/y_0=\log q$ for the normalized solutions $y_0=1+O(t)$, $y_1=y_0\log t+O(t)$. The conjugated operator annihilates $1,\log q,(\log q)^2$ and has leading coefficient $1/M$. Integration and residue extraction then give, with $A(q)=q/t$,
\begin{equation}
 -W(-t)=\Theta\sum_{j\ge1}\frac{g_j}{j^3}q^j,\qquad
 (-1)^{k-1}W_k=\sum_{j=1}^k\frac{g_j}{j^3}
                  [q^{k-j}] A(q)^k M(q).
 \label{eich}
\end{equation}
This immediately yields the first inequality in \eqref{base}.

\section{Descent in height and verification}
For the second congruence in \eqref{base} we may assume $s\ge2$, since for $s=1$ it is an identity. Take $P=p^{s-1}$ and $k=N=pP$. The term $j=N$ in \eqref{eich}, after multiplication by $N^3$, is $\sigma_3(N)\equiv 1+p^3\bmod p^5$. The terms with $\vp(j)\le s-2$ contribute at least six powers of $p$. For $j=mP$ with $1\le m<p$ we are left with
\[
 \frac{p^3 g_{mP}}{m^3}
    [q^{(p-m)P}] A(q)^{pP}M(q).
\]
Now $A(q)^P\equiv A(q^P)\bmod p$, hence $A(q)^{pP}\equiv A(q^P)^p\bmod p^2$. Only the coefficients $M_{iP}$ for $0\le i<p$ occur. The Eisenstein formulas give $M_{iP}\equiv M_i$ and $g_{mP}\equiv g_m\bmod p^3$ by the multiplicativity of $\sigma_3$ and the fact that $p\nmid6$. Modulo $p^5$ the retained sum agrees with the sum for $s=1$. This proves \eqref{base} and completes the proof of Theorem~\ref{padic}.\hfill$\square$

\textbf{An explicit digit.} Applying in addition Theorem~1 of \cite{PG11} to row $\alpha$, with $T_p=\sum_{1\le j<p/2}j^{-3}$ in $\mathbb F_p$, gives
\[
 N^3 B_{r,N}^*\equiv C_p^r(1-p^3 T_p/12)\pmod{p^4}.
\]
Neither the descent nor the transfer of five digits requires this evaluation at height one.

\textbf{Checks.} The program \texttt{verificar.py} uses exact fractions for the recurrences, the interpolation, the intervals up to degree 60, and 68 pairs of $p$-adic checks with $p=5,7,11,13,17,19,23$ and respective maximum heights $4,3,2,2,2,2,2$. The rounded widths are
\begin{center}
\begin{tabular}{rrr}\toprule
Degree $N$& Banana, $r=0$& AESZ 16, $r=1$\\\midrule
10&$2.031\cdot10^{-9}$&$1.259\cdot10^{-8}$\\
20&$2.028\cdot10^{-20}$&$1.752\cdot10^{-19}$\\
40&$7.484\cdot10^{-43}$&$9.078\cdot10^{-42}$\\
60&$1.812\cdot10^{-65}$&$2.686\cdot10^{-64}$\\\bottomrule
\end{tabular}
\end{center}
The option \texttt{--analitico} uses \texttt{mpmath} to compare \eqref{Jb}, the series for $J$, and the modular value $12L(f,3)=8.749361490801471114174854591338\ldots$. We split the Mellin integral at $1/\sqrt6$. The eta transformation gives $f(i/(6y))=36y^4f(iy)$, so the integral of $y^2f(iy)$ reduces to that of $(y^2+1/6)f(iy)$ from $1/\sqrt6$ to infinity. These quadratures provide numerical checks independent of the proof. From the article directory, using Python 3.10 or later with assertions enabled, run \texttt{python -B verificar.py} for the exact calculation. To include the quadratures, run \texttt{python -B verificar.py --analitico}.

\section{Convergence of the transformed numerators}
Theorem~\ref{padic} requires only the coefficient extraction in \S\S{}8--9. For convergence to arbitrary precision we begin with the following result from the supplement \cite[Theorem~1]{sup} to \cite{PG12}. In row $\alpha$ and for $p\nmid m$ we have
\begin{equation}
 X_s(m)-X_{s-1}(m)\in p^{3s-3\lfloor\log_p m\rfloor}\Zp,\quad X_s(m)=p^{3s}W_{mp^s}.
 \label{input}
\end{equation}

\begin{prop}
Let $p\ge5$, $s\ge1$, $r\ge0$, $e=\min(1,r)$, and $Y_s=p^{3s} B^*_{r,p^s}$, with $Y_0=2^r$. Then
\[
 \boxed{Y_s-Y_{s-1}\in p^{\min(3s,\,s+3+e)}\Zp.}
\]
The sequence converges in $\Zp$. The error at height $s$ belongs to $p^{\min(3s+3,\,s+4+e)}\Zp$.
\end{prop}
\begin{proof}
Separate the summand of index $N=p^s$, which equals $C_N^r X_s(1)$. The comparison with the preceding level has precision $3s$ by \eqref{input} and $C_N/C_{N/p}\equiv1\bmod p^{3s}$. Indeed, for the pairs in \S{}8 the sum of the reciprocals of $j(N-j)$ vanishes modulo $p^s$. It is congruent to $-1/2$ times the sum of the inverse squares of all units modulo $p^s$. Multiplication by two permutes the units, and $1-1/4$ is a unit.

For $0<k<N$ let $i=\vp(k)$ and $F_{N,k}=c_{N,k}4^{r(N-k)}C_k^r$. We claim that
\[
 \vp(F_{N,k})\ge s-i+e.
\]
The prefactor of the binomial coefficient in $c_{N,k}$ contributes $s-i$. If $2k<N$, the binomial coefficient $\binom{N+k}{2k}$ is divisible by $p$ by Lucas's theorem, since the digits below the leading digit of $N$ would require choosing $2k$ from $k$. If $2k>N$, the sum $k+k$ produces a carry into that digit and $p\mid C_k$.

For $i=0$ it suffices to multiply by $N^3W_k\in p^3\Zp$. For $i>0$,
\[
 F_{N,k}/F_{N/p,k/p}\equiv1\pmod{p^i}.
\]
Indeed, when comparing the binomial coefficients $\binom{N+k}{2k}$, the factors whose indices are multiples of $p$ cancel, and the remaining factors are $1+(N-k)/j$, $p\nmid j$. For $C_k$ they are $1+k/j$. The signs agree, and Euler's theorem compares the powers of four. Finally, $k=p^im$ with $\lfloor\log_p m\rfloor\le s-i-1$. By \eqref{input},
\[
 N^3 W_k-(N/p)^3 W_{k/p}
 =p^{3(s-i)}\big(X_i(m)-X_{i-1}(m)\big)\in p^{3i+3}\Zp .
\]
Each paired difference therefore has valuation at least $(s-i+e)+\min(i+3,3i+3)=s+3+e$, giving the bound.
\end{proof}

\textbf{Precisely where cubic descent is needed.}
To isolate the use of \eqref{input}, we can substitute the diagonal bound of \cite[\S{}10]{PG12}. In the notation of \eqref{eich}, $K(N,k)=[q^k]A^NM$ satisfies
\[
 K(N,k)-K(N/p,k/p)\in p^{2\min(\vp(N),\vp(k))}\Zp
 \quad(p\mid N,\ p\mid k).
\]
For $N=mp^i$ with $p\nmid m$, $i>0$, and $d=\lfloor\log_p m\rfloor$, pair the indices $j$ divisible by $p$ in \eqref{eich}. If $u=\vp(j)$, the change in $g$ contributes $3u$ digits and the change in $K$ at least $2\min(i,u)$. With the prefactor of valuation $3i-3u$, at least $2i-3d$ digits remain because $u\le i+d$. The unit indices contribute $3i$. Thus
\[
 X_i(m)-X_{i-1}(m)\in p^{2i-3d}\Zp.
\]
For $m=1$, $j<N$ implies $u<i$, and at $j=N$ the kernel is one at both levels. The bound then improves to $2i+1$. For the interior terms in the proposition it suffices to replace $3i+3$ by $2i+3$ without changing the conclusion for those terms. Accounting for the endpoint gives $\min(2s+1,s+3+e)$ for the total difference. This proves convergence and the entire stated bound except for one digit when $s=2$, $r\ge1$, where we use \eqref{input} only for $m=1$.

\section{Background, scope, and references}
The K3 model and the equation for the physical amplitude are due to Bloch, Kerr, and Vanhove \cite{bkv}, following earlier work on Bessel moments \cite{bbbg,do}. The continued fraction of Desbois and Ouvry is equivalent to the Domb limit. Shvets \cite{shv} gives a modular proof using Eichler integrals. The Hadamard product with central binomial coefficients already appears in the catalogue \cite{avs}. The evaluation of the moment in terms of a critical value is Zhou's theorem \cite{zhou}.

The results of this paper are the comparison of the two measures for iterated products, the exact minimum width under a degree bound, and the congruence for the transformed numerators. We use the Domb limit and the modular evaluation as background. The proof of Theorem~\ref{real} starts from the integral and its equation without assuming that limit. Theorem~\ref{padic} admits a proof independent of the cubic descent of \cite{sup}.

\markbox{The rate of approximation is expressed in terms of the degree of the polynomial. We leave open the problem of optimizing certificates that use two independent polynomials or additional information on the density of the measure. We claim neither a new irrationality measure nor a construction of algebraic cycles realizing the source term.}

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935120}{10.5281/zenodo.25935120}. The archive README lists the scripts and gives the commands for reproducing the checks.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{bkv} S. Bloch, M. Kerr and P. Vanhove.
\emph{A Feynman integral via higher normal functions}.
\arx{1406.2664}, \S\S{}2 and 7.2.
\bibitem{bbbg} D. H. Bailey, J. M. Borwein, D. Broadhurst and M. L. Glasser.
\emph{Elliptic integral evaluations of Bessel moments}. \arx{0801.0891}.
\bibitem{do} J. Desbois and S. Ouvry.
\emph{Bessel integrals, periods and zeta numbers}. \arx{1209.1036}.
\bibitem{shv} A. Shvets.
\emph{Eta-products, Eichler integrals, and the Domb Apéry limit}.
\arx{2604.06239}.
\bibitem{zhou} Y. Zhou. \emph{Wick rotations, Eichler integrals, and
multi-loop Feynman diagrams}. \arx{1706.08308}, Theorem 4.2.3.
\bibitem{avs} G. Almkvist and D. van Straten.
\href{https://doi.org/10.1007/s10801-023-01272-0}{Calabi--Yau operators
of degree two}. \arx{2103.08651}, \S{}3.1 and entry 2.52.
\bibitem{beu} F. Beukers. \emph{Supercongruences using modular forms}.
\arx{2403.03301}, \S{}9.7.
\bibitem{sup} \emph{Cubic descent in six third-order modular families}.
Supplement to \emph{Cubic descent and exceptional weights for the companion to Apéry's sequence}, Theorem~1.
\bibitem{PG11} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Supercongruences for companion solutions of third-order equations}. Research manuscript PG11.

\bibitem{PG12} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Cubic descent and exceptional weights for the companion to Apéry's sequence}. Research manuscript PG12.

\bibitem{PG16} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Inhomogeneous Picard--Fuchs equations and the arithmetic of the banana integral}. Research manuscript PG16.

\bibitem{PG17} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{Threshold behaviour and mass recovery for the banana integral}. Research manuscript PG17.

\bibitem{PG26} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c, \emph{The four-particle cut from the monodromy of a Domb period}. Research manuscript PG26.

\end{thebibliography}
\end{document}